\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb,amsthm,enumitem}
\usepackage[letterpaper,textwidth=6.20in,textheight=9.10in,centering]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,patterns,decorations.pathreplacing,fit}
\definecolor{ink}{HTML}{173754}
\definecolor{teal}{HTML}{006B65}
\usepackage[colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal,bookmarksnumbered=true]{hyperref}
\setlist{itemsep=2pt,parsep=0pt,topsep=4pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\eps}{\varepsilon}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\hypersetup{pdfauthor={Mingchang Liu},pdftitle={Embedding trees from lists of neighbours}}
\title[Embedding trees from lists]{Embedding trees from lists of neighbours}
\author{Mingchang Liu}
\date{}
\begin{document}
\begin{abstract}
Let $T$ be a $k$-edge tree whose smaller colour class $A$ has size $a$.
In a set of $n$ vertices, each member of a subset $X$ lists at least $k$
other vertices. Suppose the lists have more than $(a-1)n$ entries in all.
If the other class has at most $a/27$ nonleaves, we embed $T$ so that
each vertex of $A$ lands in $X$ and its image lists all its tree neighbours. For lists across a
bipartition, $a/2+1$ suffices. The incidence bound is sharp for this
placement. It works for every tree if any two lists share at most
$k/1000$ entries. These results give cases of the skew
Loebl--Koml\'os--S\'os conjecture.
\end{abstract}
\maketitle
\section{Introduction}
All graphs are finite and simple. A graph of minimum degree $k$ contains every tree with $k$ edges.
If only some vertices have this many neighbours, can we put one colour
class of the tree entirely at those vertices? We count incidences at
the specified vertices and allow the choice of neighbours to be asymmetric.

Let $T$ be a tree with $k\ge1$ edges and colour classes $A,B$, with
$a=|A|\le |B|$. Either class may be specified in a tie. Write $b$
for the number of \emph{nonleaves} in $B$ and put $r=a-1$.
The Loebl--Koml\'os--S\'os conjecture asks for a copy of $T$
in any nonempty graph with at least half its vertices of degree at least
$k$ \cite[Conjecture~3.3]{Stein}. An earlier formulation required
strictly more than half \cite[Conjecture~2.3]{EFLS}.
In the skew version of Klimo\v{s}ov\'a, Piguet and Rozho\v n
\cite[Conjecture~1]{KPR} the proportion is $a/(k+1)$.

Let $V$ be a finite set of $n$ labels. Each $x\in X\subseteq V$ has
a list $L_x\subseteq V\setminus\{x\}$ of at least $k$ labels.
We seek an injection $f:V(T)\to V$ such that
\[
 f(A)\subseteq X,\qquad f(v)\in L_{f(u)}
 \quad (uv\in E(T),\ u\in A).
\]
We say that $T$ \emph{embeds in the lists} if such an injection exists.
Think of a zero-one matrix with rows $x\in X$ and columns $z\in V$,
with a one at $(x,z)$ exactly when $z\in L_x$. Injectivity forbids using a
label as both a row and a column. Write $D(z)$ for the column sum.
We require
\begin{equation}\tag{\(\ast\)}\label{eq:inc}
                 e=\sum_{x\in X}|L_x|>rn .
\end{equation}

Suppose $B$ has just one nonleaf. It is adjacent to all of $A$.
Some label occurs in at least $a$ lists, so put the nonleaf there
and $A$ on $a$ of the corresponding rows. Add the remaining leaves
greedily. With two nonleaves in $B$, the label needed for one may
already be in use as a row.

For every $T$ with $a\ge2$ there is an obstruction at equality.
Mark $a-1$ vertices on each side of $K_{k,k}$ and use only the
neighbourhoods of the marked vertices as lists. They have exactly
$(a-1)n$ entries. Since $T$ is connected, its $a$ vertices in $A$
would all need marked images on the same side.

\begin{theorem}\label{thm:list}
Suppose each list has size at least $k$ and \eqref{eq:inc} holds.
If $a\ge27b$, then $T$ embeds in the lists.
It also embeds if, for some $0<\eps\le1$,
\[
                   a\ge(3+\eps)b,\qquad k\ge640a/\eps^3 .
\]
\end{theorem}

A bound on intersections lets us treat every tree.
\begin{theorem}\label{thm:overlap}
Suppose each list has size at least $k$ and \eqref{eq:inc} holds.
Then $T$ embeds in the lists whenever
$|L_x\cap L_y|\le k/1000$ for all distinct $x,y\in X$.
If the lists are neighbourhoods in a simple undirected graph, the
bound $|L_x\cap L_y|\le1$ suffices for every $k$.
\end{theorem}

For $k\ge5000$, Appendix~\ref{sec:exceptions} allows up to $s-1$
exceptional partners per row, if every other pair of lists shares at most $k/5000$ entries, for integers $1\le s\le k/1000$ with $100s\le r$.
For $k\ge2000$ Corollary~\ref{cor:plane} applies to points on circles
of prescribed radii. Proposition~\ref{prop:sharp} shows that equality
can fail even for unit distances in the rational plane and $b=1$.

In a nonempty graph on $n$ vertices, take any set $X$ of at least
$an/(k+1)$ vertices of degree at least $k$ and use their neighbourhoods
as lists. Since $ka/(k+1)>a-1$, both theorems give
the skew conjecture in their respective ranges, with $A$ placed
in the specified set $X$. For the ordinary half proportion, the conjecture
holds in large dense graphs \cite[Theorem~1.5]{HlP}, \cite{Cooley},
and for large $k$ with fixed positive slack in both thresholds
\cite[Theorem~1.2]{HKPS}. For the skew conjecture see Rozho\v n
\cite[Theorem~4.2]{Roz} for diameter at most five and
\cite[Theorem~1]{KPR} for large dense graphs with degree slack at
each fixed proportion.

\begin{corollary}\label{cor:four}
If a nonempty $n$-vertex graph has no $4$-cycle and at least
$an/(k+1)$ vertices of degree at least $k$, it contains $T$ with
every vertex of $A$ at a vertex of degree at least $k$.
\end{corollary}
\begin{proof}
Two distinct vertices have at most one common neighbour. Apply
Theorem~\ref{thm:overlap} to the neighbourhoods of the high-degree vertices.
\end{proof}
Soffer \cite{Soffer} proved the half-proportion assertion for
graphs of girth at least seven. Here only $4$-cycles are excluded.
For comparison, with average degree greater than $k-1$, Sacl\'e and
Wo\'zniak \cite{SaW} proved containment of every $k$-edge tree in
$C_4$-free graphs. Balasubramanian and Dobson \cite[Corollary~14]{BD}
proved it for $K_{2,s}$-free graphs when $s\ge2$ and $k>12(s-1)$.
Neither result prescribes the images of a colour class.

\subsection{The tree after removing leaves}
Remove the original leaves of $B$ and call the remaining tree $T'$.
We may always restore the removed vertices. At each step at most $k-1$
other labels besides the parent are in use, and the parent has at
least $k$ choices. For $b=0$ the tree is a star. The opening example
handles $b=1$. In the proofs we may therefore assume $b\ge2$.

In $T'$ call the vertices of $A$ \emph{rows} and the nonleaves of
$B$ \emph{columns}. The $m$ nonleaf rows are the \emph{connectors}.
The sum of degrees on each side is $a+b-1$, so
$1\le m\le b-1$ and $b\le a-1$. The connectors and the $b$ columns
induce a tree, the \emph{skeleton}. Write $\ell(y)$ for the number
of pendant rows adjacent to column $y$ in $T'$. The sum of these
loads is $a-m$. A pendant row may have had many leaf neighbours in $T$.

\begin{lemma}\label{lem:tour}
For $b\ge2$, contract one incident edge at every connector in the skeleton.
The resulting tree on the columns has an order $y_1,\ldots,y_b$
with connected prefixes (a \emph{connected order}) and
\[
           S_i:=\sum_{j=1}^i\ell(y_j)\ \ge\
              \frac{i(a-m)}{2b-2}\qquad(1\le i\le b).
\]
\end{lemma}
\begin{proof}
Take a closed tour using each edge once in each direction.
Assign the load of each column to one visit and zero to its other
visits. From each of the $2b-2$ weights subtract their mean and
start just after a minimum partial sum. Every initial sum is now
nonnegative. List columns in order of first visit. The first $i$
visits lie among the first $i$ distinct columns, so their total
weight before subtraction is at most $S_i$.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,line cap=round,
 col/.style={draw=ink,circle,fill=white,thick,inner sep=2pt},
 row/.style={fill=ink,circle,inner sep=2pt}]
\draw[teal,thick] (0,0)--(4,0) (1,0)--(1,1) (7.6,1)--(7.6,0)--(10.9,0);
\draw[ink] (-.63,.48)--(0,0)--(-.63,-.48) (1,1)--(1.64,1.36)
 (4.65,.48)--(4,0)--(4.65,-.48);
\foreach \x/\y in {-.63/.48,-.63/-.48,1.64/1.36,4.65/.48,4.65/-.48}
 \node[row] at (\x,\y){};
\foreach \x/\n in {1/1,3/2} \node[row,label=below:{$x_\n$}] at (\x,0){};
\draw[ink,->,thick] (5.27,.35)--node[above]{contract}(6.8,.35);
\foreach \x/\y/\z/\n in {0/0/below/1,2/0/below/2,1/1/left/3,4/0/below/4}
 \node[col,label=\z:{$y_\n$}] at (\x,\y){};
\foreach \x/\y/\z/\n/\w/\l in {7.6/0/below/1/above right/2,
 9.25/0/below/2/above/0,7.6/1/left/3/right/1,10.9/0/below/4/above/2}
 \node[col,label=\z:{$y_\n$},label={[teal]\w:$\l$}] at (\x,\y){};
\end{tikzpicture}
\caption{In $T'$ on the left, rows are solid and columns hollow.
Deleting the pendant rows and contracting $x_1y_1$ and $x_2y_2$
gives the tree on the right. The numbers give the loads.
On the tour $y_4,y_2,y_1,y_3,y_1,y_2,y_4$, adding $y_3$ reuses $x_1$.}
\label{fig:contract}
\end{figure}
An edge of the contracted tree stands for a path of length two in
the skeleton. When a column joins a connected prefix, its connector
may already be present (Figure~\ref{fig:contract}). Otherwise one
new connector suffices. Section~\ref{sec:scales} uses this order to
protect the choices for the pendant rows. Section~\ref{sec:hub}
gives the constant $16$ for one large load (Proposition~\ref{prop:hub}). In
Section~\ref{sec:overlap} we place the pendant rows immediately and
keep replacements available.

There is a useful comparison with the extremal theorem for
antidirected trees, conjectured by Addario-Berry et al.\ \cite{AB}.
For proofs see Santos, Stein and Williams \cite[Theorem~6.1]{SSW},
Riordan and Scott \cite[Theorem~8 and the deduction of Conjecture~3]{RS},
DeBiasio \cite[Theorem~1.1]{DB} and Frederickson \cite[Theorem~1.2]{Fred}.
Orient each incidence from its row to its column, allowing opposite
arcs. Orient $T'$ from $A$ to $B$. Since it has $a+b-1$ edges, the
general theorem suffices at more than $(a+b-2)n$ incidences.
Here the minimum list size together with a condition on the tree or
the intersections saves $(b-1)n$ incidences. The common-neighbour
condition in Theorem~\ref{thm:overlap} controls only common
out-neighbours, unlike the forbidden orientations in
Stein and Trujillo-Negrete \cite[Theorem~1.2]{ST}.

\subsection{When the two sets are disjoint}
If the row and column labels come from disjoint sets, there is
a simpler condition in terms of the number of connectors.

\begin{theorem}\label{thm:weight}
Suppose $b\ge2$. Let a finite bipartite graph with shores $X,Y$ have minimum degree
at least $K$ on $X$ and more than $(a-1)|Y|$ edges. If
\[
                 K(a-m)\ge2(b-1)(a-1),
\]
then it contains $T'$ with the rows in $X$ and the columns in $Y$.
\end{theorem}

Say the lists \emph{cross a bipartition} if $V=U_1\cup U_2$ is a
partition and every $x\in X$ lists only vertices in the other part.
The lists need not be symmetric.

\begin{corollary}\label{cor:bip}
Suppose the lists cross a bipartition, have size at least $k$ and
satisfy \eqref{eq:inc}. For $b\ge2$, the tree $T$ embeds in the lists if
$k(a-m)\ge2(b-1)(a-1)$. In particular, $a-m\ge b-1$ suffices,
as does $a\ge2(b-1)$.
\end{corollary}
\begin{proof}
For some $j\in\{1,2\}$ the lists on $X\cap U_j$ have more than
$(a-1)|U_{3-j}|$ entries, by summing over the parts. Apply
Theorem~\ref{thm:weight} to these rows and the opposite part with
$K=k$, then restore the leaves of $B$. The last two assertions
follow from $k\ge2a-1$ and $m\le b-1$.
\end{proof}

For comparison, on disjoint shores of sizes at least $a-1$ and $b-1$
respectively, Waite and Aydin \cite[Proposition~5.4]{WA} give the
bound $(a-1)|Y|+(b-1)(|X|-a+1)$ without a row minimum. The degree and load conditions here remove
the second term.
Section~\ref{sec:weights} proves a version of Theorem~\ref{thm:weight}
using the whole row degree sequence. Section~\ref{sec:paths} treats
trees for which the load can be far from the beginning of any connected
order.
\section{Embedding the skeleton in stages}\label{sec:scales}

We place the skeleton first and reserve enough neighbours for the
pendant rows by Hall's theorem. A difficulty arises when a new column
uses a label needed by an earlier column as a row. We shall protect
the labels in the tight Hall inequalities. To ensure that the resulting
restrictions leave us a choice, we look for a starting subtree in a
sequence of nested matrices.

\subsection{A weighted count}

We adapt the permutation method for the Erd\H{o}s--S\'os conjecture
\cite{Astra,RS}. We use the rotation at a failed suffix and the tail
reversal from the proof of Liu and Ning \cite[Lemma~3.1]{LN}.
Since the two allowed sets can overlap, we permute the original labels.

\begin{lemma}\label{lem:weighted}
Let \(U\subseteq X\), \(W\subseteq V\), and \(0\le\delta_z\le1\)
for \(z\in W\). Suppose a given tree with \(x\ge1\) row vertices
and \(y\ge1\) column vertices has no injective embedding with rows
in \(U\) and columns in \(W\) respecting the lists. Then
\[
 \sum_{u\in U}\sum_{z\in L_u\cap W}\delta_z
 \le (y-1)|U|+(x-1)\sum_{z\in W}\delta_z .
\]
\end{lemma}
\begin{proof}
It suffices to use unit weights, then restrict to the columns with
\(\delta_z\ge t\) and integrate over \(0<t\le1\).
Write \(S_v=U\) or \(W\) according to the type of a tree vertex \(v\).
For a tree \(H\) rooted at \(v\), consider permutations \(\pi\) of
\(V\) beginning with \(u\in S_v\). A label in the opposite allowed set is
eligible if it forms an incidence with \(u\), always read from row
to column. Let \(b_H(\pi)\) count eligible labels up to and including
the end of the shortest prefix containing a copy of \(H\) rooted at
\(u\). The copy may use the labels in any order. If there is no copy,
count all eligible labels and add one. Let \(B_H\) be the sum over
these permutations divided by \((n-1)!\).

Cut a root edge \(vw\), leaving \(P,Q\) rooted at \(v,w\), respectively.
Let \(Y(\pi)\) consist of eligible \(z\) for which the suffix beginning
at \(z\) contains no copy of \(Q\) rooted there. Rotating
\((u,L,z,L')\) to \((z,L',u,L)\) gives a mark at \(u\) counted by
\(b_Q\), since the prefix before \(u\) fails and the same incidence
is eligible. The mark recovers the rotation, so the normalised sum of
\(|Y(\pi)|\) is at most \(B_Q\).

Reverse the tail following the shortest prefix witnessing \(P\),
doing nothing if there is none. This involution gives an order \(\pi'\)
with \(b_H(\pi')\le b_P(\pi)+|Y(\pi)|+1\).
If \(P\) has no witness, \(b_P\) alone suffices.
Otherwise the first eligible \(z\) outside \(Y(\pi)\) in the reversed
tail completes \(H\). Its old suffix supplies \(Q\), disjoint from
the prefix for \(P\). If there is no such \(z\), the bound covers
all eligible labels and the extra one.
Thus \(B_H\le B_P+B_Q+|S_v|\). A singleton contributes zero, so
each edge costs at most the size of its parent's allowed set.
Rooting the missing tree at a row gives
\[
 \sum_{u\in U}|L_u\cap W|+|U|=B_H\le y|U|+(x-1)|W| .\qedhere
\]
\end{proof}

\subsection{The nested matrices}

\begin{proof}[Proof of Theorem~\ref{thm:list}]
Assume \(b\ge2\). In the order of Lemma~\ref{lem:tour}, put
\(P_j=\{y_1,\ldots,y_j\}\) and write \(\ell(J)=\sum_{y\in J}\ell(y)\).
Thus \(S_j=\ell(P_j)\ge\alpha j\), where
\(\alpha=(a-m)/(2b-2)\). The subtree joining \(P_j\) in the skeleton
has exactly these \(j\) columns and at most \(j-1\) connectors.
It grows at each step by adding the new column at an existing
connector or by first adding one connector at an old column.

Use the following parameters in the two ranges of the theorem.
The constant \(C\) will enter the incidence count.
\[
\renewcommand{\arraystretch}{1.25}
\begin{array}{c@{\quad}cccc}
 \text{range}&c&f&C&\text{load bound}\\ \hline
 a\ge27b &11/4&a+2b&5/4&\alpha>13\\
 a\ge(3+\eps)b,\ k\ge640a/\eps^3
 &\eps/12&\lceil7a/\eps\rceil&2&\alpha>1+\eps/2
\end{array}
\]
The last column follows from \(m\le b-1\).
We prune in decreasing order of the indices. Once we find a starting
subtree, we extend it in the reverse order, so the available sets only grow.

Run rounds indexed by \(b,\lfloor b/2\rfloor,\lfloor b/4\rfloor,
\ldots,1\), in that order. Denote the matrix just before round \(i\)
by \(G_i^-\) and the one just after by \(G_i\), starting with the
full matrix. Discard the columns of original degree
\(D<a-\lceil ci\rceil\). Then repeatedly delete any row of current
degree below \(f\) or column of current degree below \(2i\) until
neither is possible. Deleting a row leaves the column of the same
label available if still present, and conversely.

\smallskip
\noindent\emph{Starting and extending a copy.}
Either of the following suffices to start.
\begin{enumerate}[label=(\roman*)]
\item A column of \(G_1\) has \(D\ge a\). Use it for \(y_1\).
\item For some \(i\), the subtree joining \(P_i\) embeds in \(G_i^-\)
on columns with \(D\ge a+i\). For \(i=1\) this means just one such
column.
\end{enumerate}
After placing \(P_j\), let \(Z_j\) be the set of column labels used.
For \(J\subseteq P_j\), let \(N(J)\) be the union of the
\emph{original} incoming row sets of its images. We maintain
\begin{equation}\label{eq:scale-hall}
 |N(J)\setminus Z_j|\ge a-\ell(P_j\setminus J)
 \qquad(\varnothing\ne J\subseteq P_j).
\end{equation}
The right side is $m+\ell(J)+\ell(P_b\setminus P_j)$. It reserves
all connectors, the rows demanded by $J$ and the entire load of the
unplaced columns. We count used connector labels on the left and
deduct all $m$ together at the end. Thus a protected label may still
serve as a connector.
The inequality holds initially in (i) since a row excludes its own label, and
in (ii) since at most \(i\) labels are lost.

To add \(y_j\), use \(G_i\) for the least index \(i\ge j\).
It contains the copy so far. Indeed, immediately after a start of
type (ii) at \(i<b\), the next larger round index \(i'\)
satisfies \(G_{i'}=G_i^-\), and the matrices only grow as \(j\)
increases.
We have \(i\le2j-1\), since \(\lfloor i/2\rfloor<j\).

Write \(h=j-1\). Call a nonempty \(J\subseteq P_h\) tight if
equality holds in \eqref{eq:scale-hall} at stage \(h\).
Unions of intersecting tight sets are tight, by submodularity of
the left side and modularity of the right side, applying the bound
also to the intersection. Thus maximal tight sets are disjoint.
Each of their columns has \(D\ge a-\lceil2ch\rceil\) by the index
bound at its placement. At most \(h-1\) other column labels can be
among its incoming rows, so tightness gives
\[
 \ell(P_h\setminus J)\le h-1+\lceil2ch\rceil\le(1+2c)h.
\]
In the first range this is at most \(13h/2<S_h/2\), so there is at most
one maximal tight set. In the second, their number is at most
\[
 \frac{S_h}{S_h-(1+\eps/6)h}
 \le\frac{1+\eps/2}{\eps/3}\le\frac{9}{2\eps}.
\]

Protect \(N(J)\setminus Z_h\) for each maximal tight set \(J\)
against use as new column labels. Each contributes at most \(a\)
labels, hence at most \(f-2b\) are protected in total in either range.
If needed, place a new connector first, using the column minimum
\(2i\) and avoiding the fewer than \(2j\) occupied labels.
Choose the new column at its connector, avoiding both protected and
occupied labels. This is possible by the row minimum \(f\).
Protection preserves every old tight inequality, and the others
have integral slack. For a nonempty old set \(J\subseteq P_h\),
the right side of \eqref{eq:scale-hall} can only decrease. For
\(J\cup\{y_j\}\) it returns to the old value. For the new singleton
at most \(h\) labels are lost. Since \(i\le2j-1\le3h\), the load bounds
give \(ci\le 3ch<S_h-h\), hence \(h+\lceil ci\rceil\le S_h\) by integrality.
This proves the induction.

At \(j=b\) the right side of \eqref{eq:scale-hall} is \(m+\ell(J)\).
Removing all \(m\) connector labels still leaves Hall's condition
for the pendant rows, with \(\ell(y)\) copies of the demand at \(y\).
Their assignment completes \(T'\), and we restore the deleted leaves.

\smallskip
\noindent\emph{Forcing a start.}
Suppose both starts fail. We shall show that the total positive
surplus \(D-r\) is covered by the deficits on columns discarded
at the beginnings of rounds, contrary to \eqref{eq:inc}.
Let \(W_i\) be the rows removed in round \(i\) and put
\(S=\sum_i i|W_i|\), \(\lambda_i=ci/a\). When a row is removed,
mark its incidences with columns still present. On each of its
other original incidences record a claim of size \(\lambda_i\).
There are at most \(f-1\) marks per row, so the total claims satisfy
\begin{equation}\label{eq:scale-claims}
 R\ge c(k-f+1)S/a .
\end{equation}
A column discarded at the beginning of round \(i\) receives claims
only in that or later rounds, totalling at most
\(\lambda_iD\le\lceil ci\rceil\le r-D\).
Columns remaining at the end have no claims and \(D\le r\) by failure
of (i).

It remains to consider columns \(z\) deleted by the current degree
test, say in round \(j\). At most \(2j-1\) incidences are unmarked,
and their claims have rate at most \(\lambda_j\). Write \(n_z\)
for the number of marks at \(z\). Assign each of them weight
\[
 \delta_z=\frac{(D-r)_++(2j-1)\lambda_j}{n_z},
 \qquad n_z\ge D-2j+1\ge a-(2+c)j>0 .
\]
Write \(R=R_0+R_1\) for the claims on columns removed by the original
and current degree tests, respectively. Put \(F=\sum_z n_z\delta_z\),
summed over the latter columns. If \(F\le R\), then
\[
 \sum_{D>r}(D-r)\le F-R_1\le R-R_1=R_0\le\sum_{D<r}(r-D),
\]
contradicting \eqref{eq:inc}. It remains to prove \(F\le R\).

For a mark made in round \(i\) we have \(i\ge j\). We claim
\begin{equation}\label{eq:scale-weight}
 \delta_z\le1,\qquad
 \delta_z\le Ci/a\quad\text{if }D<a+i .
\end{equation}
For \(D\le r\) use
\(\delta_z\le 2i\lambda_i/(a-(2+c)i)\), at most \(i/a\) since
\(a/i\ge 2+3c\) in both ranges. For \(D>r\),
\[
 \delta_z\le\frac{D-r+(2i-1)\lambda_i}{D-2i+1}.
\]
This fraction increases with \(D\) towards one since
\(r>(2i-1)(1+\lambda_i)\) by \(a\ge3i\) and \(\lambda_i\le11/108\).
At \(D=a+i-1\) it is at most \((1+2\lambda_i)i/(a-i)\).
The coefficient of \(i/a\) is at most
\((1+11/54)/(1-1/27)=5/4\) in the first range and
\((1+2/36)/(1-1/3)<2\) in the second. This proves
\eqref{eq:scale-weight}. In particular, marks with \(D<a+i\)
contribute at most \(CfS/a\) in total.

For the remaining marks in round \(i\), let \(M_i\) consist of the
columns counted in \(F\) that are present in \(G_i^-\) and have
\(D\ge a+i\). Failure of (ii) excludes the subtree joining \(P_i\)
on \(W_i,M_i\). For \(i=1\) we have \(M_i=\varnothing\).
Otherwise this tree has \(i\) columns and at most \(i-1\) rows.
Lemma~\ref{lem:weighted} bounds the weight of these marks by
\[
 i|W_i|+i\sum_{z\in M_i}\delta_z .
\]
For a column occurring in this sum put \(d=\min\{b,D-a\}\).
It occurs only at indices \(j\le i\le d\), so their sum is less
than \(2d\) by successive halving. Also
\(n_z\ge D-2d+1\ge a-d\).
Its total contribution to the second term is therefore at most
\(2b n_z\delta_z/(a-b)\). Summing gives
\[
 \left(1-\frac{2b}{a-b}\right)F\le (1+Cf/a)S .
\]
In the first range \(k\ge2a-1\), so by \eqref{eq:scale-claims}
\[
 F\le\frac{13}{12}\left(1+\frac54\cdot\frac{29}{27}\right)S
 =\frac{3289}{1296}S\le\frac{275}{108}S\le R .
\]
In the second range the coefficient of \(F\) is at least
\(\eps/(2+\eps)\ge\eps/3\). Using \(f/a\le8/\eps\) and
\(f-1\le7a/\eps\) gives
\[
 F\le\frac{51}{\eps^2}S
 \le\frac{640-7}{12\eps^2}S\le R .
\]
This is the required contradiction.
\end{proof}
\section{A column with many pendant neighbours}\label{sec:hub}

When one column carries a large load, we can reserve its pendant
neighbours until the end. This leaves enough unused labels to fill
all other columns greedily and lowers the factor $27$ in
Theorem~\ref{thm:list} to $16$ in this case.

\begin{proposition}\label{prop:hub}
Suppose that $b\ge2$, $a\ge16b$ and some column $y$ of $T'$ has
$\ell(y)\ge3b$. Then every list system with $|L_x|\ge k$ for all
$x\in X$ and satisfying~\eqref{eq:inc} admits an embedding of $T$.
\end{proposition}

For $a\ge3b^2$ such a column exists automatically, since
$\sum_y\ell(y)=a-m\ge a-b+1>b(3b-1)$.
In particular, $a\ge16b$ suffices for $2\le b\le5$.

\begin{proof}
We seek an image $z$ of $y$ with at least $a$ incoming rows.
If $D(z)$ is close to $a$, we must keep those rows available by
avoiding their labels when we place the other columns. We therefore
prune the incidence matrix twice, raising the row minimum in the
second round to allow for these exclusions.

Put
\[
  t=m+b-1\le 2b-2,\qquad q=a-2b,\qquad f=t+a+b-2.
\]
Discard the columns of original degree below $q$. Repeatedly delete
a row or column of current degree below $t$ until all remaining rows and columns have degree at least $t$.
Starting with the resulting matrix, repeat with row minimum $f$ and
column minimum $t$. Deleting a row leaves the column with the same
label in place if it is still present, and conversely.

Either of the following choices of $z$ suffices.
\begin{enumerate}[label=\textup{(\roman*)}]
\item a column surviving the first round with $D(z)\ge a+b-1$,
\item a column surviving the second round with $a\le D(z)\le a+b-2$.
\end{enumerate}
In the corresponding matrix grow the skeleton from $z$, in case~(ii)
forbidding the $D(z)$ original incoming row labels of $z$ as images
of further columns. Before each step at most $t$ labels have been
used. The parent cannot be its own neighbour, so at most $t-1$
choices are lost to used labels. The extra exclusions in case~(ii)
affect only steps from rows to columns, where $f\ge t+D(z)$.

Return to the original matrix and place the pendant rows away from
$y$ first. At each such step at most
\[
  (a-\ell(y)-1)+(b-1)<q
\]
incoming rows are blocked by used row and column labels, since the
parent column cannot block itself. Every column of the skeleton has
original degree at least $q$. Finally, among the incoming rows of $z$,
at most $b-1$ labels in case~(i) and none in case~(ii) have been used
as columns. This leaves at least $a$ rows before excluding the
$a-\ell(y)$ used row labels. We can thus fill $y$ and restore the
original leaves of $B$.

Suppose neither choice exists. Let $W$ and $U$ be the rows deleted
in the first and second rounds, respectively. Mark an incidence when
its row is deleted if its column is still present. The numbers of
marks in the two rounds satisfy
\[
  J_W\le(t-1)|W|,\qquad J_U\le(f-1)|U|.
\]
Every column of degree $D\ge q$ deleted during the rounds has at
least $D-t+1$ marks. All columns with $D\ge a+b-1$ were deleted
in the first round, so their marks cover their surplus $D-r$.
Those with $a\le D\le a+b-2$ were deleted by the end of the second
round and have surplus at most $b-1$ on at least $a-2b$ marks.
Consequently, with $c=b/(a-2b)<1$,
\[
  \sum_{D(z)>r}(D(z)-r)
  \le J_W+cJ_U\le (t-1)|W|+c(f-1)|U|.
\]

We bound the deficit on the columns discarded at the outset by
counting their incidences with $W\cup U$. Each later column deletion leaves
at most $t-1$ unmarked incidences on that column, against at least
$q-t+1$ marks. On surviving columns every incidence from a deleted
row is marked. Since $(t-1)/(q-t+1)\le1/6$, at least
\[
  k(|W|+|U|)-\tfrac76(J_W+J_U)
\]
incidences from these rows go to columns of degree $D<q$. Each such
column has deficit $r-D\ge 2b\ge 2cD$. Hence
\[
  \sum_{D(z)<r}(r-D(z))\ge
  2c\left[
    \bigl(k-\tfrac76(t-1)\bigr)|W|
    +\bigl(k-\tfrac76(f-1)\bigr)|U|\right].
\]
For the first coefficient, $t-1<2b\le a/8$ gives
$k-\tfrac76(t-1)>a$, so the coefficient exceeds $2b>t-1$.
For the second we have
$\tfrac53(f-1)\le\tfrac53(a+3b-5)\le 2a-1\le k$.
Hence $2c(k-\tfrac76(f-1))\ge c(f-1)$.
Thus the total deficit covers the total surplus, contradicting
\eqref{eq:inc}.
\end{proof}
\section{Lists with bounded intersections}\label{sec:overlap}

We now allow any number of nonleaf columns. Each time we place a
column of $T'$, we place all its row children with it. We first
ensure that each remaining column of the incidence matrix has
enough incoming rows before collisions with used labels are counted.

\begin{lemma}\label{lem:peel}
Let $1\le q<\rho<k$ be integers. Suppose $|L_x|\ge k$ for $x\in X$
and $e>\rho n$. Put
\[
  C=k/\rho,\qquad p=\lfloor k-Cq\rfloor,\qquad \beta=p+1.
\]
Some submatrix on rows $X'\subseteq X$ and columns $Y'\subseteq V$
has more than $\rho|Y'|$ incidences, minimum row degree at least
$\beta$ and minimum column degree at least $q+1$. In particular,
some column in $Y'$ has at least $\rho+1$ incoming rows in $X'$.
\end{lemma}

\begin{proof}
Repeatedly delete a row of current degree at most $p$ or a column
of current degree at most $q$, treating the two copies of a label
separately. After $u$ row and $v$ column deletions, the number $J$
of lost incidences satisfies
\[
   ku\le J\le pu+qv.
\]
Indeed, all original incidences of the deleted rows are lost, and
each loss is counted at the first deletion of an endpoint. Thus
$v\ge Cu$. The change in the number of incidences minus $\rho$ times
the number of columns is
\[
   \rho v-J\ge (\rho-q)v-pu\ge 0,
\]
since $p\le C(\rho-q)$. This surplus stays positive, so when deletions
stop the mean column degree exceeds $\rho$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:overlap}]
Assume $b\ge2$ and write $D_1\ge\cdots\ge D_b\ge2$ for the column
degrees of $T'$. With $d=D_2-1$ we have
\begin{equation}\label{eq:overlap-degrees}
  \sum_{i=1}^b(D_i-1)=r,\qquad 2d+b-2\le r,\qquad D_1\le a-1.
\end{equation}
By \eqref{eq:inc} we can apply Lemma~\ref{lem:peel} with $\rho=r$
and $q=d+t$, choosing $t\ge0$ below. Thus $C=k/r>2$.
For each surviving row $x$ fix
a palette $Q_x\subseteq L_x\cap Y'$ of size $\beta$. We use it to
choose columns. In the other direction we keep the full incoming set
\[
   I(y)=\{x\in X':y\in L_x\},\qquad |I(y)|\ge D_2+t\quad(y\in Y').
\]
Root $T'$ at a column of degree $D_1$, place it at a column with
at least $a$ incoming rows and place its neighbours on distinct such
rows. Using a label in either role excludes it in both.

Consider a row already placed at $x$ and one of its unplaced column
children. At least two vertices remain to be placed, since the child
itself has a row child. Thus if $N$ vertices have been placed,
\begin{equation}\label{eq:overlap-used}
   N-1\le a+b-3\le 2(r-d).
\end{equation}
Call a label \emph{fresh} if it is neither occupied nor reserved.
A fresh $y\in Q_x$ fails if $I(y)$ has too few unused labels for the
new row children. There are at most $D_2-1$ such children, so failure
requires at least $t+1$ used labels in $I(y)\setminus\{x\}$.
The label $y$ itself never belongs to $I(y)$.

\smallskip\noindent
\emph{Symmetric lists with intersections of size at most one.}
Take $t=0$. We charge each unavailable $y\in Q_x$ to a used label
other than $x$. For a fresh failure choose a used label in
$I(y)\setminus\{x\}$. If $y$ already represents a column, choose
the image of one of its row neighbours other than $x$. This is
possible since all its neighbours are in place. In both cases the
charge is to a row $s\ne x$ with $y\in L_s\cap L_x$, so no two
such charges coincide.

If $y$ represents a row, charge it to the label $w$ of its parent
column. Then $w\in L_y$ by the embedding and $x\in L_y$ by symmetry. These labels are distinct, so two
such rows cannot have the same parent. Only a fresh failure $y'$
could also be charged to $w$, since $w$ represents a column. But then
$w\in X'$ and symmetry gives $y\in L_w$, so $L_x\cap L_w$ contains
both $y$ and $y'$. This proves injectivity of the charges.
Since $\beta>C(r-d)>N-1$, we can place the
new column and its children, and repeat until $T'$ is embedded.

\smallskip\noindent
\emph{Arbitrary lists with intersections of size at most $c$,
where $1\le c\le k/1000$.}
If the lists are pairwise disjoint then $e\le n\le rn$, a contradiction.
This disposes of $k<1000$ in the asymmetric case. Otherwise we may
take $c=\lfloor k/1000\rfloor$.
If $a\le k/3$, take $t=\lfloor r/12\rfloor$. As $x\notin Q_x$,
at most $N-1$ choices are occupied. By \eqref{eq:overlap-used}
the number of fresh choices exceeds
\[
   (C-2)(r-d)-Ct\ge (k-2r)/2-k/12\ge k/12.
\]
Each used label in $X'\setminus\{x\}$ belongs to $I(y)$ for at most
$c$ choices $y\in Q_x$. Thus at most $2rc/(t+1)\le24c$ fresh
choices fail, and again we can continue.

Suppose now $a>k/3$. If a row has too few choices left, its palette
contains so many of the used labels that every other row has room
for all the required stars. We will move the row before placing
any of its children.

Take $t=\lceil r/14\rceil$. Here $k\ge1000$ and $r>k/3-1$,
so $C<3.01$ and $d+t<r$. At each column of degree at least three
in $T'$ reserve one extra incoming row when placing its children.
At the root this is possible since $D_1+1\le a$. Count the reserved
labels as used and keep them all distinct. The number $h$ of
reservations in the completed embedding satisfies
\[
  h\le r-b,\qquad
  h\le 2+\sum_{i=3}^b(D_i-2)\le r-2d-b+4
\]
by \eqref{eq:overlap-degrees}. Hence $M=a+b+h\le 2r+1\le k$ and
$M-\beta<5+Ct$, since $\beta>C(r-d)-Ct$. Put $R=85c$ and
$F=5+Ct+R$. We will use
\begin{equation}\label{eq:overlap-room}
    \beta>k/2-Ct>2F+c+R+2.
\end{equation}
Indeed $3Ct+12+256c\le 3k/14+3C+12+256k/1000<k/2$.

Let $U$ consist of the occupied and reserved labels. When expanding
a row at $x$, reject a fresh $y\in Q_x$ if at least $t$ members of
$I(y)\setminus\{x\}$ lie in $U\cup Q_x$. Each such member accounts
for at most $c$ choices of $y$, so the number rejected is at most
\[
    (M+\beta)c/t\le 2kc/t\le28Cc<R.
\]
Every remaining fresh choice has at least $D_2$ incoming rows outside
$U\cup Q_x$, enough for the children and any reservation. Thus if
the row has $g$ column children and $|Q_x\setminus U|\ge g+R$, place
all their stars in turn, recalculating rejections after each step.
Only the new column uses a label of $Q_x$ at each step.

Suppose $|Q_x\setminus U|<g+R$ before placing any of the $g\ge1$ children.
Each missing star needs at least two labels, so $|U|\le M-2g$ and
\[
    |U\setminus Q_x|<M-2g-(\beta-g-R)<F-g.
\]
In particular $g<F$ and $|U\cap Q_w|<F+c$ for every other surviving
row $w$, by the intersection bound.

If the parent column has a reserved row, interchange it with $x$,
keeping $x$ in reserve. Otherwise the parent has degree two.
Keep the label $z$ of its other row neighbour fixed. By
\eqref{eq:overlap-room} more than $R$ choices in $Q_z$ are fresh.
Apply the same rejection test at $z$ to choose a fresh column $y$
and a row $w\in I(y)\setminus(U\cup Q_z)$. Replace the parent column
and the row at $x$ by $y$ and $w$, freeing the two old labels only
after both choices. This preserves every required incidence, even
when the parent is the root, since the row at $x$ has no placed
children.

Either change adds at most two labels to $U$, so the replacement row
has at most $F+c+2$ used labels in its palette. By
\eqref{eq:overlap-room} this leaves more than $F+R>g+R$ fresh
choices. It can therefore place all $g$ stars immediately.
Each expansion finishes one row. Once $T'$ is
embedded, release any reservations and restore the deleted leaves
of $B$ using the original lists.
\end{proof}
\section{Prescribed distances and sharpness}\label{sec:geom}

\begin{corollary}\label{cor:plane}
Let \(P\) be a finite set in the real plane. Assign a radius \(\rho_x>0\)
to each \(x\in P\), and let \(d(x)\) count the points of \(P\) at
distance \(\rho_x\) from \(x\). Put \(X=\{x\in P:d(x)\ge k\}\).
If \(k\ge 2000\) and
\[
                    \sum_{x\in X}d(x)>(a-1)|P|,
\]
then there is an injection \(f:V(T)\to P\) with \(f(A)\subseteq X\)
such that \(\|f(u)-f(v)\|=\rho_{f(u)}\) for every edge \(uv\) with
\(u\in A\). In particular, taking all radii equal to one gives a
unit-distance copy of \(T\).
\end{corollary}

\begin{proof}
Circles with distinct centres meet in at most two points.
Use their point sets as lists in Theorem~\ref{thm:overlap}.
\end{proof}

The same argument works in the plane over any field of characteristic different
from two, with a prescribed nonzero value of
\(Q(y-x)=(y_1-x_1)^2+(y_2-x_2)^2\) at each \(x\).
Indeed, subtracting two circle equations gives a line. If three
points of the line lay on one of the circles, substitution of
\(y=y_0+tw\) with \(w\ne0\) would give a polynomial identity.
Then \(Q(w)=0\) and \(w\cdot(y_0-x)=0\). Since \(w^\perp\) is
one-dimensional and contains \(w\), this forces \(Q(y_0-x)=0\),
a contradiction.

For a fixed nonzero dot product \(\lambda\) the same conclusion holds
for every \(k\ge1\) and every finite \(P\subseteq F^2\) over any
field \(F\), with \(d(x)\) now counting
\(y\in P\setminus\{x\}\) such that \(x\cdot y=\lambda\).
The relation is symmetric and distinct nonzero vectors \(x\) give
distinct lines. Thus Theorem~\ref{thm:overlap} applies with overlap
at most one.

\begin{proposition}\label{prop:sharp}
For every \(a\ge2\), \(k\ge2a-1\) and integer \(g\ge5\), there are
a \(k\)-edge tree \(T\) with smaller or tied class \(A\) of size \(a\) and
a finite nonempty set \(P\subset\mathbb Q^2\) whose unit-distance
graph has girth at least \(g\) and satisfies
\[
              \sum_{x\in X}d(x)=(a-1)|P|,
              \qquad X=\{x\in P:d(x)\ge k\},
\]
where \(d\) denotes degree in this graph. No copy of \(T\) maps
\(A\) into \(X\). If \(k\ge a^2\), the examples can be chosen to
exclude every copy of \(T\).
\end{proposition}

\begin{proof}
Mark \(r=a-1\) vertices on each side of \(K_{k,k}\) and delete
all edges between unmarked vertices. The marked vertices have degree
\(k\), the others degree \(r\), and every vertex has exactly \(r\)
marked neighbours. This last count gives the required equality by
summing over all vertices.

For sharpness we use a tree with \(b=1\). Join a centre to the \(a\)
vertices of \(A\) and distribute \(k-a\) further leaves among them. The other class has size \(k-a+1\ge a\).
The centre would need \(a\) marked neighbours if \(A\) were mapped
into the marked set. For \(k\ge a^2\) we can give each vertex of \(A\)
at least \(a-1\) leaves, forcing it by degree into the marked set
in every copy.

To preserve these local counts and increase the girth, use the
modulo-two homology cover in edge coordinates (see \cite[\S2.3]{AGS}).
For the current connected graph \(G\), fix \(o\in V(G)\) and write
\(\partial F\) for the vertices of odd degree in an edge set \(F\).
In the cube on \(E(G)\) take the induced subgraph on the sets
\[
       F\subseteq E(G),\qquad
       \partial F=\{o\}\mathbin{\triangle}\{v\}
       \quad\text{for some }v\in V(G).
\]
Project \(F\) to \(v\) and inherit its mark. Toggling an edge gives
another such set precisely when the edge meets \(v\), and then the
projection moves to its other endpoint. Thus the projection maps
each neighbourhood bijectively onto the corresponding neighbourhood
in \(G\).

A cycle projects to a closed walk without immediate reversals, so its
edges contain a cycle of \(G\). Every edge used is traversed at least
twice, since each coordinate returns to its initial value. Hence the
girth at least doubles. Iterate on the component containing
\(\varnothing\) until the desired girth is reached, taking at least
one cover so that the final graph is an induced subgraph of a cube.
We count a forest as having infinite girth.

Since $g\ge5$, distinct vertices have at most one common neighbour.
It remains to realise the cube with exactly its edges at unit distance.
For drawings of cubes in the plane see Erd\H{o}s, Harary and Tutte
\cite[p.~120]{EHT}. We need rational coordinates and must avoid all
unwanted unit distances. For the Cartesian product with \(K_2\)
(compare \cite{HP}), take
a second copy of the previous point set translated by a rational unit
vector \(u\), starting with a single rational point. For each nonzero
old difference \(d\), exclude \(u=-d\) and the line
\(2d\cdot u=-\|d\|^2\). Only finitely many points of the unit circle
are excluded, and the vectors
\(\bigl((1-t^2)/(1+t^2),2t/(1+t^2)\bigr)\), \(t\in\mathbb Q\),
give infinitely many choices. The copies are disjoint and the only
unit distances between them join corresponding points. Restricting
to the induced subgraph gives \(P\).
\end{proof}

For each fixed example the same graph occurs over \(\mathbb F_p\)
for all sufficiently large primes \(p\). Reduce the coordinates
modulo \(p\), avoiding their denominators and preserving the nonzero
coordinate differences and the nonzero values \(Q(x-y)-1\).
Only finitely many primes are excluded.
\section{Row degrees on disjoint shores}\label{sec:weights}

Let $G$ be a bipartite graph with disjoint shores $X,Y$. We seek an
embedding of $T'$ with its $a$ rows in $X$ and its $b\ge2$ columns in
$Y$. Disjointness lets us fill the pendant rows in reverse order
without losing a single neighbour to a column image. We first give a
criterion that takes account of all row degrees, including those below
the minimum in Theorem~\ref{thm:weight}. For $b=1$, the strict
incidence bound alone gives a column of degree at least $a$ by averaging.

Fix any order $y_1,\ldots,y_b$ with connected prefixes in the contracted
tree of Lemma~\ref{lem:tour}. Put $S_0=0$, $S_i=\sum_{j=1}^i\ell(y_j)$ for $i\ge1$, and
\[
 c_i=r-S_i\quad(0\le i<b),\qquad
 W(t)=
 \begin{cases}
  0 & t\le b-1,\\[2pt]
  \displaystyle\min_{0\le i<b,\ c_i>0}\frac{t-i}{c_i} & t>b-1.
 \end{cases}
\]
Here $c_0=r>0$ and $c_i\ge m-1$ since $S_i\le a-m$.

\begin{theorem}\label{thm:row-sum}
If $\sum_{x\in X} W(d_G(x))>|Y|$, then $G$ contains the required
embedding of $T'$.
\end{theorem}

\begin{proof}
Starting with $G$, run rounds $i=b-1,b-2,\ldots,0$. In round $i$
first discard every remaining column of \emph{original} degree below
$a-S_i$. Then repeatedly delete a row of current degree at most $i$
or a column of current degree below $\min\{i,m\}$ until neither is
possible. Thus isolated columns are allowed at the end of round zero.
Denote the remaining graph after round $i$ by $G_i$, so that
$G_0\subseteq\cdots\subseteq G_{b-1}$.

Suppose a column survives in $G_0$ and place $y_1$ there. After placing
$i$ columns and their connecting subtree, extend it to $y_{i+1}$
inside $G_i$. The new column attaches through an existing connector or
through a new one adjacent to an old column. In the latter case at most
$\min\{i-1,m-1\}$ connectors have been used, so the old column has a
free row neighbour. In either case the connector sees at least $i+1$
columns and hence a fresh one. This embeds the skeleton, with the image
of each $y_{i+1}$ of original degree at least $a-S_i$.

Now return to $G$ and fill the pendant rows at $y_b,\ldots,y_1$ in
this order. At $y_{i+1}$ the rows already used and those needed here
total
\[
 m+\sum_{j=i+1}^b\ell(y_j)=a-S_i.
\]
Only used rows can block neighbours, so this completes the embedding.

Suppose instead that all columns are deleted. Then no row survives round
zero. A row of original degree $t>b-1$ splits $W(t)$ equally among its
neighbours deleted before it. A row deleted in round $i$ has at least
$t-i$ such neighbours. Consider a column deleted in round $j$. At its
deletion at most $c_j$ neighbouring rows remain, by the original degree
test or by the bound $\min\{j,m\}-1\le c_j$ for a current degree
deletion. Only these rows can contribute to the column. If $c_j>0$,
each contributing row was deleted in a round $i\le j$ and gives at most
\[
 \frac{W(t)}{t-i}\le\frac{W(t)}{t-j}\le\frac1{c_j}.
\]
Thus every column receives at most one, contrary to the hypothesis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weight}]
Since $m\ge1$, the product hypothesis forces $K\ge2(b-1)\ge b$.
For $K\ge b$ it suffices that the chosen order satisfy
\begin{equation}\label{eq:load-order}
 K S_i\ge ir\qquad(0\le i<b).
\end{equation}
Lemma~\ref{lem:tour} gives such an order when
$K(a-m)\ge2(b-1)r$. Then $c_i\le r(1-i/K)$, and for $t\ge K$
we have $t-i\ge t(1-i/K)$. Hence $rW(t)\ge t$, with equality by
the term $i=0$. Summing over the rows gives the assertion by
Theorem~\ref{thm:row-sum}.
\end{proof}

The strict incidence bound is necessary for unrestricted shore sizes.
The complete bipartite graph with $a-1$ rows and $K$ columns attains
equality and has too few rows. The factor two in the tour estimate
reflects a limitation of connected orders. Take a path on $b$ columns
with a separate connector between consecutive columns and equal positive
loads at the two ends only. Every connected prefix of size $b-1$ contains
exactly half the load, so the factor $2$ in $2(b-1)$ cannot be replaced
by a smaller constant in Lemma~\ref{lem:tour}. Section~\ref{sec:paths} treats long
paths by a different argument.

\subsection*{Shore sizes and high vertices}
If $X\ne\varnothing$, two useful cases of Theorem~\ref{thm:weight} are
\[
\begin{array}{lll}
 |Y|\le |X|, & d_G(x)\ge a\quad(x\in X), & a-m\ge2(b-1),\\
 |Y|\le2|X|, & d_G(x)\ge2a-1\quad(x\in X), & a-m\ge b-1.
\end{array}
\]
Indeed the degree sums exceed $r|Y|$, and the indicated loads give the
required product bound in both cases. Neither case restricts the number
of columns of large degree.

Suppose now that a nonempty bipartite host with shores $U_1,U_2$ has
at least half its vertices in the set $H$ of vertices of degree at
least $k$. For some $j\in\{1,2\}$ the sets $X=H\cap U_j$ and
$Y=U_{3-j}$ satisfy $2|X|\ge|Y|$, by adding the two differences.
Both shores are nonempty as $k\ge1$. We can place $A$ in this $X$
and all of $B$ in $Y$ whenever some connected order satisfies
\begin{equation}\label{eq:high-order}
 2c_i<k-i\qquad(0\le i<b).
\end{equation}
Indeed $k\ge2a-1$ and \eqref{eq:high-order} give $W(d_G(x))\ge W(k)>2$
on $X$, using cross degrees to $Y$. Apply Theorem~\ref{thm:row-sum}
and restore the original leaves of $B$ at high parents. In particular
$k(a-m)\ge2(b-1)r$ suffices, since then $rW(k)=k>2r$ for the tour order.

In a general host take $O=V(G)\setminus H$ and let $t_x=|N_G(x)\cap O|$
for $x\in H$. A failure to embed $T$ implies
$\sum_{x\in H}W(t_x)\le |O|$ for every connected order, by applying
Theorem~\ref{thm:row-sum} across this cut and restoring the leaves in
the full graph. In particular, for $K\ge b$ satisfying
\eqref{eq:load-order},
\[
 \sum_{x\in H:\,t_x\ge K}t_x+
 \frac{K}{K-b+1}\sum_{x\in H:\,t_x<K}(t_x-b+1)_+
 \le r|O|,
 \qquad z_+=\max\{z,0\}.
\]
For $b-1<t<K$ this follows because $(t-i)/(1-i/K)$ decreases with
$i$ and is least at $b-1$. Thus rows with no neighbours in $O$ are
allowed, while every row above the threshold contributes its full
cross degree.

\subsection*{Using edges among high vertices}
When the cut alone is sparse, edges within $H$ can supply most of the
tree. The following criterion allows both colours in the high set and
applies for every $b$.

\begin{proposition}\label{prop:mixed}
Let $T$ have $k$ edges and $\lambda$ leaves. In an arbitrary host choose
nonempty $X$ of minimum ambient degree at least $k$ and a set $Y$
disjoint from $X$. Suppose every vertex
of $X$ has at least $k-s$ neighbours in $X$, where $0\le s\le k$ is an
integer. Each of the following additional hypotheses suffices for a
copy of $T$. In (iii) the degree condition inside $X$ may be omitted.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $s\le\lambda$.
\item $\lambda<s\le(k+1)/2$, each vertex of $X$ has at least $s-\lambda$
neighbours in $Y$, and each vertex of $Y$ has at least $s$ neighbours
in $X$.
\item $s\ge(k+1)/2$ and each vertex on either side has at least $s$
neighbours across the cut.
\end{enumerate}
\end{proposition}

\begin{proof}
For $k=1$ a single high vertex suffices. In (iii) grow $T'$ across
the cut with $A$ in $X$, since $b\le a-1$ and $a\le s$, then restore
the leaves of $B$. For (i) and (ii) remove \emph{all} leaves once to
obtain a tree $F$ of order $k+1-\lambda$. In (i) this is at most
$k-s+1$, so grow $F$ greedily inside $X$ and attach the leaves last.

In (ii) we need to place $s-\lambda$ vertices of $F$ outside $X$.
Take any subtree $C$ of $F$ of order $2s-\lambda$, possible since
$2s\le k+1$. Each component of $T-C$ attaches by one edge and contains
an original leaf. Thus at least $2(s-\lambda)$ vertices of $C$ have
all their $T$-neighbours in $C$. Choose $s-\lambda$ of these in a single
colour class, forming an independent set $I$. Grow $C$ from a vertex
outside $I$, putting $I$ in $Y$ and the other $s$ vertices in $X$.
The cross degrees suffice in both directions, and an $X$ parent has
at least $k-s\ge s-1$ neighbours in $X$, excluding itself.

No further vertex needs a parent in $I$. Finish $F$ in $X$ greedily,
using exactly $k+1-\lambda-|I|=k-s+1$ images there. Every leaf parent
lies in $X$, so the ambient degrees finish the embedding.
\end{proof}

More generally, in (ii) a smaller subtree $C$ containing such a set
$I$ of size $s-\lambda$ allows the minimum from $Y$ to $X$ to drop
to $|C|-|I|$.

For an example where the mixed degrees matter, join a clique of order
eight to an independent set of order three and take the ten-edge path.
Its two ends lie in $B$, so $b=4$. The eight high vertices each have
cross degree three and hence weight zero. Part~\textup{(ii)} applies
with $s=3$ and the clique as $X$.
\section{A path with a rooted tree at one end}\label{sec:paths}

When the pendant rows lie at opposite ends of a long path, a
connected order can leave much of the load until the last step.
We shall instead reverse parts of the path, keeping a tree fixed
at its first end. We use a variant of P\'osa's path rotations
\cite[Lemma~1]{Posa}. The shore bound $|Y|\le2|X|$ comes from
choosing high-degree rows on one side of a nonempty bipartite host
with at least half its vertices of degree at least $k$, as in
Section~\ref{sec:weights}.

\begin{theorem}\label{thm:rooted}
Let $F$ be a tree with $f\ge1$ rows and $h\ge1$ columns. Mark a
row $x_1$ and a column $c$ of $F$. For integers $J,t,u\ge1$, add
the path
\[
  x_1 y_1 x_2 y_2 \dotsm x_J y_J
\]
meeting $F$ only at $x_1$, and attach $t$ new leaf rows to $c$
and $u$ to $y_J$. Put $a=f+J-1+t+u$ and $w=f+u-2$.
This tree embeds respecting the shores in every finite simple bipartite graph
with disjoint shores $X,Y$, $X\ne\varnothing$, $|Y|\le2|X|$ and
minimum row degree at least
\begin{equation}\label{eq:rooted-degree}
  K=\max\{2a-1,\ 2J+4w+h+2\}.
\end{equation}
Neither marked vertex has a prescribed image.
\end{theorem}

Figure~\ref{fig:reverse}(a) shows the tree. Thus $2a-1$ suffices whenever $2t\ge2w+h+1$. In general the extra
degree in~\eqref{eq:rooted-degree} is $\max\{0,2w+h+1-2t\}$,
independent of $J$.

\begin{corollary}\label{cor:two-ends}
For $J,t,u\ge1$ put $a=J+t+u$. Under the same shore assumptions,
minimum row degree $2a-1$ suffices for a path of length $2J$
between two columns with $t$ and $u$ additional leaf rows at
its ends.
\end{corollary}
\begin{proof}
Orient the path so that $t\ge u$, and take
$F$ to be the edge $cx_1$. Then $w=u-1$.
\end{proof}
The degree bound is best possible since $K_{a-1,2a-2}$ has only
$a-1$ rows. At degree $2a-1$ even one extra column beyond the
allowed ratio fails in $K_{a-1,2a-1}$.

\begin{proof}[Proof of Theorem~\ref{thm:rooted}]
Trim each row to degree $K$. Call a column \emph{large} if its
degree after trimming is at least $a$. We reserve the $t$ leaves
at $c$ until last, requiring $c$ to have a large image. Suppose
the tree is absent. We shall distribute one unit from each row
among its neighbours so that each column receives less than
$1/2$, contradicting $|Y|\le2|X|$.

\smallskip\noindent
\emph{Prefixes.}
A witness of level $j$, $1\le j\le J$, at a row $v$ consists of a
copy of $F$ with $c$ large, extended to $v=x_j$ along
$x_1 y_1 \dotsm y_{j-1} x_j$. We use the same letters for vertices
and their images. The extension is empty at $j=1$ and otherwise
meets $F$ only at $x_1$. Write $j(v)$ for the greatest possible
level, taking it to be zero if there is no witness.

For $j(v)>0$, let $\mu(v)$ count the neighbours of $v$ present
in \emph{every} witness of level $j(v)$ at $v$. Divide its unit
equally among the other neighbours. Since $\mu(v)\le h+j(v)-1<K$,
each share is $1/(K-\mu(v))$. In particular, whenever $v$ pays a
column $y$, we can choose a maximum-level witness at $v$ avoiding $y$.

\smallskip\noindent
\emph{Rows of level zero.}
On these rows and all columns repeatedly delete a row of current
degree below $h$ or a column of current degree below $f$. No large
column survives. From such a column as $c$ we could grow $F$
greedily in the remaining graph, giving its image of $x_1$ positive
level.

Each deleted row divides its unit equally among its neighbours
deleted before it, of which there are at least $K-h+1$. Each
surviving row uses all $K$ neighbours in the trimmed graph.
A deleted column receives only from rows present at its deletion,
and a surviving column only from surviving rows. The respective
totals from level zero are therefore at most
\[
   \frac{f-1}{K-h+1}<\frac12
   \qquad\text{and}\qquad
   \frac{a-1}{K}<\frac12,
\]
since $K-h\ge 2J+4w+2\ge4f$. Each share is at most $1/(K-h+1)$.

\smallskip\noindent
\emph{Counting payers.}
Fix a column $y$ receiving a payment from a row of positive level.
Call any row paying $y$ a payer, including those at level zero. Among the payers of positive level
choose $z$ maximising
$(j(z),\mu(z))$ lexicographically. Take a witness at $z$ of level
$j=j(z)$ avoiding $y$. Of its path rows $x_1,\dots,x_j=z$, let
$g$ be the number that do not pay $y$.

If $j<J$, any neighbour of $y$ outside the witness has level at
least $j+1$ by extending through $y$, so cannot pay $y$. If $j=J$,
at most $u-1$ neighbours lie outside the witness. Otherwise we could
use $y$ as $y_J$, attach $u$ leaves there and then the last $t$
at $c$, where at most $a-t$ rows have been used. Including the
$f-1$ other rows of $F$, at most $w$ payers lie off the path.
Every share is at most $1/(K-h-j+1)$. If $2g\ge j$, the total
is thus at most
\[
  \frac{j/2+w}{K-h-j+1}<\frac12.
\]

\smallskip\noindent
\emph{Reversing a suffix.}
Truncation gives $j(x_i)\ge i$. Figure~\ref{fig:reverse}(b,c) shows the reversals.
Suppose $2g<j$. Consider a payer $x_i$ with $i\ge2$ and
$j(x_i)<j$. Its predecessor $x_{i-1}$ cannot pay $y$, and
$y_{i-1}$ cannot be adjacent to $z$. Indeed, either possibility
lets us follow the path to $x_{i-1}$, cross to $z$ via $y$ or
$y_{i-1}$ respectively, and follow the path backwards to $x_i$.
This gives a witness of level $j$ there, preserving $F$.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,line cap=round,
 col/.style={draw=ink,circle,fill=white,thick,inner sep=2pt},
 row/.style={fill=ink,circle,inner sep=2pt},
 new/.style={teal,very thick},alt/.style={teal,thick,densely dotted},
 old/.style={ink!55,densely dashed}]
\draw[ink,fill=ink!4] (-.85,0) ellipse (.85 and .39);
\draw[ink] (-2.38,.44)--(-1.35,0)--(-2.38,-.44) (0,0)--(2.2,0)
 (3.05,0)--(4.5,0) (5.53,.44)--(4.5,0)--(5.53,-.44);
\foreach \s in {-1.92,-3.33}{\begin{scope}[yshift=\s cm]
 \draw[ink,fill=ink!4] (-.85,0) ellipse (.85 and .39);
 \draw[old] (2.7,0)--(5.4,0);
 \draw[new] (0,0)--(.6,0) (1.2,0)--(2.7,0) (5.4,0)--(6,0) (6.6,0)--(8.1,0);
\end{scope}}
\draw[new] (2.7,-1.92)--(3.6,-1.92)--(5.85,-1.15)--(8.1,-1.92)
 (2.7,-3.33) to[bend left=13] (8.1,-3.33);
\draw[alt] (4.5,-1.92) to[bend left=12] (8.1,-1.92);
\foreach \x/\y in {-2.38/.44,-2.38/-.44,5.53/.44,5.53/-.44}
 \node[row] at (\x,\y){};
\foreach \x/\p/\n in {0/below right/1,1.8/below/2,3.5/below/J}
 \node[row,label=\p:{$x_{\n}$}] at (\x,0){};
\foreach \x/\n in {.9/1,4.5/J} \node[col,label=below:{$y_{\n}$}] at (\x,0){};
\node[col,label={[yshift=6pt]above:$c$}] at (-1.35,0){};
\path (-3.55,0) node{(a)} (-.58,0) node{$F$} (2.63,0) node{$\cdots$}
 (-2.38,.06) node{$\vdots$} (-2.8,0) node{$t$}
 (5.53,.06) node{$\vdots$} (5.95,0) node{$u$};
\node[col,label=above:{$y$}] at (5.85,-1.15){};
\foreach \s/\p in {-1.92/b,-3.33/c}{\begin{scope}[yshift=\s cm]
 \path (-3.55,0) node{(\p)} (-.85,0) node{$F$}
  (.9,0) node{$\cdots$} (6.3,0) node{$\cdots$};
 \foreach \x/\q/\n in {0/below right/1,1.8/below/i-2,3.6/below/i-1,5.4/below/i}
  \node[row,label=\q:{$x_{\n}$}] at (\x,0){};
 \foreach \x/\n in {2.7/i-2,4.5/i-1,7.2/j-1}
  \node[col,label=below:{$y_{\n}$}] at (\x,0){};
 \node[row,label=right:{$x_j=z$}] at (8.1,0){};
\end{scope}}
\end{tikzpicture}
\caption{(a) The tree of Theorem~\ref{thm:rooted}, with rows solid and
columns hollow. In (b) and (c) thick edges form the new path to $x_i$
and dashed edges are dropped. (b) An edge $x_{i-1}y$ would give $x_i$
level at least $j$, as would the dotted edge if we keep $x_{i-1}y_{i-1}$.
(c) The edge $y_{i-2}z$ bypasses $x_{i-1}$ and gives level at least $j-1$.}
\label{fig:reverse}
\end{figure}

Of these lower-level payers, let $d$ count those for which
$i\ge3$ and $y_{i-2}$ is adjacent to $z$, and let $l$ count
the rest. Their predecessors are distinct, so $l+d\le g$.
We claim that
\[
  \mu(z)\le h+2g-2l-d,\qquad
  \mu(x_i)\le h+2g-2\quad\text{for the $d$ payers above}.
\]
Indeed, any path column between two payers can be replaced by $y$.
Hence outside $F$ only columns incident along the path with a
nonpayer can contribute to $\mu(z)$. Allow two slots per nonpayer, one for each flanking
column, even if a column is counted twice or a slot is empty at the
first row. At each of the $l+d$ predecessors
the following column misses $z$. For the $l$ predecessors the
preceding path column is absent or also misses $z$. This gives
the first bound. For each of the $d$ payers, follow the path to
$y_{i-2}$, go straight to $z$, then backwards to $x_i$. This
witness has $j-1$ path rows, hence is maximal at $x_i$.
It avoids~$y$. The only missing path row is the nonpayer $x_{i-1}$,
so the same replacement argument gives the second bound.

\smallskip\noindent
\emph{Total at $y$.}
Let $\sigma=1$ if $x_1$ pays $y$ at level below $j$, and $0$
otherwise. For the path payers of level $j$ use $\mu(v)\le\mu(z)$.
Counting these first, then the $d$ payers, then all others gives
the bound
\[
  \frac{j-g-l-d-\sigma}{K-h-2g+2l+d}
  +\frac{d}{K-h+2-2g}
  +\frac{l+w+\sigma}{K-h-j+1}.
\]
Put $p=j-g+w$, $s=l+w+\sigma$ and $q=s+d$. Then
$q\le g+w+\sigma\le p$ since $2g<j$. By $K-h\ge2j+4w+2$ the
three denominators are at least $2p+q+s$, $2p$ and $p+q$,
respectively. Indeed the differences are at least
$2-2\sigma$, $2w+4$ and $2w+3-\sigma$ respectively. If $q=0$
then $\sigma=0$. Otherwise one of the last two numerators is positive. Thus the total is strictly less than
\[
   \frac{p-q}{2p+q+s}+\frac{q-s}{2p}+\frac{s}{p+q}.
\]
For fixed $p,q$ this is convex in $s$ on $[0,q]$. At $s=0$ it
falls short of $1/2$ by $q(p-q)/(2p(2p+q))$, and at $s=q$
it equals $1/2$. This proves the
required contradiction.
\end{proof}

In the bipartite host above, if $T'$ has the form in
Theorem~\ref{thm:rooted} and $k\ge K$, embed it there and restore the
leaves of $B$. For Corollary~\ref{cor:two-ends}, $k\ge2a-1$ suffices.

\begin{proposition}\label{rem:short-path}
For the two-ended path of Corollary~\ref{cor:two-ends}, suppose
instead that $X\ne\varnothing$, $|Y|\le|X|$ and the minimum row degree is at least
$a$. For each integer $0\le g<J$ put
\[
   M=\min\{J,2g+1\},\qquad P=J-g+u-1,\qquad Q=\min\{P,g+u\}.
\]
The tree embeds if for every such $g$,
\[
   \frac{P}{a-M}
   +Q\max\left\{0,\frac1{a-J+1}-\frac1{a-M}\right\}\le1.
\]
\end{proposition}
For example, at $t=u=2$ and $J=5$ the five values are
$9/10,14/15,1,3/4,1/2$.
Here every connected order has $c_5=6$ in
Section~\ref{sec:weights}, so $W(9)\le4/6$.

\begin{proof}
Trim to degree $a$ and use the same payments with $F=cx_1$.
Level-zero rows have no large neighbour and pay $1/a$ to each
neighbour. Set $\mu=0$ for these rows in this proof.
At a column with a positive-level payer there are at most $P$
payers, strictly fewer if $j<J$. The replacement argument gives
$\mu(z)\le M$ even when $2g\ge j$. At most $Q$ payers have lower
level by the predecessor argument, counting also $x_1$ and the
$u-1$ possible outside payers. Each such payer has $\mu\le J-1$ and gives at most $1/(a-J+1)$.
Each payer of highest level gives at most $1/(a-M)$.
This gives the displayed bound, strictly if $j<J$.
A column paid only by level-zero rows receives at most $(a-1)/a$,
since those rows have no large neighbour. A large column exists
by averaging. It cannot receive at $j=J$, since it would then have
at most $J+u-1<a$ neighbours. Thus every column receives at most
one unit and at least one receives less, contrary to $|Y|\le |X|$.
\end{proof}
\section{Questions}

Does the incidence bound \eqref{eq:inc} alone suffice for all
trees, with every list still of size at least $k$? A positive answer
would give the skew conjecture with a prescribed class of images.
The difficulty is to use many of the incoming neighbours of a
column without sacrificing labels needed elsewhere as columns.

Even disjoint shores present a question.
Let $X,Y$ be the shores of a finite bipartite graph with more than
$(a-1)|Y|$ edges. Suppose each vertex of $X$ has degree at least $2a-1$. For $b\ge2$, must every tree with $a$ rows, $b$ columns and all
column degrees at least two embed with its rows in $X$?

By Theorem~\ref{thm:weight}, the remaining case has fewer than
$b-1$ leaves. The shore count in Corollary~\ref{cor:bip} shows
that a positive answer would suffice for all lists crossing a
bipartition. How low can the minimum row degree be taken? Degree $b-1$
can fail even at the strict incidence bound, since $K_{a,b-1}$ has more than $(a-1)(b-1)$
edges but only $b-1$ columns.

A first test is to add one leaf to the path in
Corollary~\ref{cor:two-ends}. Take $2s+1$ columns and $2s$ intervening
rows, with two pendant rows at each end and one at the middle column.
Then $a=2s+5$. A connected prefix of $2s$ columns misses an endpoint,
so $S_{2s}\le3$ and
\[
       W(2a-1)\le\frac{2s+9}{2s+1}<2\qquad (s\ge4).
\]
Thus the criterion fails for every connected order when
$|Y|=2|X|$ and every row has degree $2a-1$.
\appendix
\section{Large intersections on a sparse graph of pairs}\label{sec:exceptions}

A few pairs of rows may have arbitrarily large intersections.
The difficulty is that a replacement for a row whose palette is nearly
full may have precisely the same palette. We reserve several possible
replacements and show that the rows which require a change form a clique
in the graph of exceptional pairs.

\begin{theorem}\label{thm:exceptions}
Let $T$ be a $k$-edge tree with smaller or tied colour class $A$,
$a=|A|$ and $r=a-1$. Let $V$ have $n\ge1$ labels. Take $X\subseteq V$ and
lists $L_x\subseteq V\setminus\{x\}$ of size at least $k$ for $x\in X$.
Let $k\ge5000$ and take integers $1\le s\le k/1000$ and
$1\le c\le k/5000$.
Suppose there is a simple graph $E$ on $X$ of maximum degree at most
$s-1$ such that $|L_x\cap L_w|\le c$ for all distinct nonadjacent rows
$x,w$ in $E$. If
\[
             \sum_{x\in X}|L_x|>\rho n,\qquad \rho=\max\{r,100s\},
\]
then $T$ embeds with $A$ in $X$ and every edge respecting its row list.
\end{theorem}

Thus~\eqref{eq:inc} suffices when $100s\le r$. For every target the
hypothesis on the sum follows from $|X|\ge n/2$, since $\rho<k/2$.
The graph $E$ is undirected even when the lists are asymmetric.

\begin{proof}
Call a pair of distinct rows \emph{regular} if it is a nonedge of $E$,
and put $E[x]=\{x\}\cup N_E(x)$, of size at most $s$.
It suffices to embed $T'$ in the case $b\ge2$. Order its column degrees
$D_1\ge \cdots\ge D_b\ge2$ and set $d=D_2-1$. Since
$\sum_i(D_i-1)=r$, we have
\[
 \zeta:=r-2d-b+2=D_1-D_2+\sum_{i\ge3}(D_i-2)\ge0,
 \qquad D_1+d+b-2\le a .
\]
Root $T'$ at a column of degree $D_1$. Apply Lemma~\ref{lem:peel}
with $C=k/\rho$, $q=d+t<\rho$ and $t$ specified below.
For each surviving row choose a palette $Q_x\subseteq L_x\cap Y'$
of size $\beta=\lfloor k-Cq\rfloor+1$. We retain all incoming rows
$I(y)=\{x\in X':y\in L_x\}$ when placing neighbours of a column.
Thus $|I(y)|\ge D_2+t$ and we can place the root at a column with
at least $a$ incoming rows. Each label can be used only once across
both types.

\smallskip
\noindent\emph{The case $k-2r+2\zeta\ge k/10$.}
Take $t=\lfloor 3\rho/100\rfloor$, so $q\le \rho/2+t<\rho$.
Place the root's neighbours on distinct incoming rows. At any placed
row $x$ insert one child column together with its row children.
Before this step the number $N$ of used labels is at most $a+b-2$.
As $x\notin Q_x$, $Cr\le k$ and $C>2$, the number of unused choices
in $Q_x$ is at least
\begin{align*}
 \beta-(N-1)
 &> k-Cr/2-r+(C/2-1)(b-2)+C\zeta/2-Ct\\
 &\ge k/2-r+\zeta-3k/100\ge k/50 .
\end{align*}
An unused column that offers fewer than $d$ unused incoming rows
outside $E[x]$ has at least $t-s+2$ used incoming rows regular to $x$.
Each such row belongs to $I(y)$ for at most $c$ choices $y\in Q_x$.
Since $N\le2r$ and $t-s+2>\rho/50$, the number of failures is at
most $Nc/(t-s+2)<100c\le k/50$. This suffices at every step, as each new column needs at most
$d$ children.

\smallskip
\noindent\emph{The case $k-2r+2\zeta< k/10$.}
Now $r>0.45k$, $\rho=r$, $\zeta<0.05k$ and $C<20/9$.
Take $t=\lfloor k/32\rfloor$. Then $q\le r/2+t<r$ and
$\beta>k/2-Ct>0.43k$.
We place all child columns of a row in one step, including their row
children. A row awaiting this step has only its parent column in place.

\smallskip
\noindent\emph{Reservations.}
At every degree-two column choose a regular pair of endpoints, also
when the column is the root. At a larger column placing $j$ new rows
($j=D_1$ at the root), reserve alternatives among its incoming rows.
If $j\le2s+1$, give each new row its own distinct regular alternative.
From $2j+s$ choices take $j$ disjoint regular pairs successively, as
more than $s$ choices remain before the last pair. If $j>2s+1$, reserve
a common set of $2s+1$ further rows. Either rule needs at most $j+3s+1$
choices. The root has enough, since
\[
 a-D_1\ge d+b-2\ge (r-\zeta)/2>0.2k .
\]
The total number of reservations is at most $h=2\zeta+4s+2$.
The first two columns in degree order cost at most $2s+1$ each.
Each other column of degree at least three costs at most
$D_i-1\le2(D_i-2)$.

Let $U$ include all labels used, reserved or retired in a change of
placement. It only grows. The reserves at different columns are disjoint and
avoid occupied and retired labels. A row awaiting expansion has only
its parent column in place, so no other adjacency needs to be
preserved in a change. Each change below adds at most two labels.
Thus, while at most $s$ changes have occurred,
\[
 |U|\le M:=a+b+h+2s=2r-2d+\zeta+6s+5<1.057k .
\]
Using $q=d+t<r$, $2r<k$ and $5\le0.001k$ gives
\[
 M-\beta < (2r-k)(1-q/r)+2t+\zeta+6s+5 < 0.12k .
\]

\smallskip
\noindent\emph{Choosing columns.}
We adapt the rejection test of Section~\ref{sec:overlap}. For a row
$x$ reject $y\in Q_x\setminus U$ if
\[
       |I(y)\cap ((U\cup Q_x)\setminus E[x])|\ge t-4s .
\]
Each row counted here is regular to $x$, so it contributes to at most
$c$ choices of $y$. Since $\beta\le k$ and
$t-4s\ge k/32-1-4s>0.027k$, the number rejected is at most
\[
                \frac{(M+\beta)c}{t-4s}< R:=80c .
\]
At every remaining choice at most $t-4s-1$ regular incoming rows lie
in $U\cup Q_x$. Discarding also the at most $s$ members of $E[x]$
leaves at least $D_2+3s+1$ incoming rows outside $U\cup Q_x\cup E[x]$.
These suffice for the children and reservations, including regularity
with $x$ at degree two.
Thus if $x$ has $g\ge1$ child columns and $|Q_x\setminus U|\ge g+R$,
we can place them successively, repeating the test each time.
Only the column itself consumes a label of $Q_x$ at each insertion.

\smallskip
\noindent\emph{Changing a row.}
For $g\ge1$ call $x$ crowded if $|Q_x\setminus U|<g+R$. Put
$F=M-\beta+R<0.136k$. We shall use
\[
             \beta>3F+R+c,\qquad \beta>2F+R+c+2 ,
\]
which follow from $R\le0.016k$ and $\beta>0.43k$.
Suppose $x$ is crowded. At least $g$ columns and $g$ rows remain to be placed, so
$|U|\le M-2g$. Consequently
\[
 |U\setminus Q_x|<F-g,\qquad g<F,\qquad
 |U\cap Q_w|<F+c \quad\text{for $w\in X'$ regular to $x$}.
\]
Each crowded $x$ leaves more than $\beta-F-R$ labels of $Q_x$ in $U$
permanently. Two regular crowded rows would therefore force
$|U|>2(\beta-F-R)-c>M$. We retire each crowded label, so all crowded
rows are distinct and form a clique in $E$. This bounds the number of changes by $s$.
Indeed, the same argument applies at the test for an $(s+1)$st change,
while $|U|\le M$ still holds.

If the parent column has degree at least three, replace $x$ by its
private alternative or a regular member of the common set. At most $s-1$ earlier changes and
at most $s$ exclusions in $E[x]$ leave a choice. At a degree-two
parent keep its other endpoint $z$, regular to $x$. Since
$|U\cap Q_z|<F+c$, there is an unrejected column in $Q_z\setminus U$.
Move the parent there and replace $x$ by an incoming row outside
$U\cup Q_z\cup E[z]\cup E[x]$. Of the $D_2+3s+1$ choices guaranteed
at $z$, at most $s$ lie in $E[x]$. Only the two edges of the moved
column are affected, even when it is the root.
Retire the old labels. In either case the replacement $w$ is regular
to $x$ and now $|U\cap Q_w|<F+c+2$. Thus $|Q_w\setminus U|>g+R$,
so we can place its children immediately. This completes the induction.
Release all unused labels and restore the deleted leaves.
\end{proof}

\begin{corollary}\label{cor:exception-deletion}
With $k,s,c,\rho$ as in Theorem~\ref{thm:exceptions}, let $G$ be a
$T$-free graph on $n$ vertices. Let $H$ be the set of vertices of degree
at least $k$ and suppose $|H|\ge n/2$. Form the graph $E$ on $H$
by joining pairs with more than $c$ common neighbours in $G$.
Reducing the maximum degree of $E$ to at most $s-1$ requires at least
\[
 |H|-\lfloor \rho n/k\rfloor\ge \frac{k-2\rho}{2k}n\ge\frac{n}{2k}
\]
vertex deletions. When $100s\le r$ the middle bound is $(k-2a+2)n/(2k)$.
\end{corollary}

\begin{proof}
Suppose $E[X]$ has maximum degree at most $s-1$. Give the rows of $X$
their original neighbourhoods in $G$ as lists.
If $k|X|>\rho n$, Theorem~\ref{thm:exceptions} gives a copy of $T$.
Thus $|X|\le\lfloor\rho n/k\rfloor$. In particular we can delete a
centre with at least $s$ remaining neighbours in $E$ at each of the first
$|H|-\lfloor\rho n/k\rfloor$ steps. The resulting stars may share leaves.
\end{proof}
\section*{AI statement}
GPT-6.3 Astra, Claude Opus 5.5 and Gemini 4 Carbon assisted with this work. Their contributions included developing and checking the proofs, preparing the manuscript and reviewing the mathematical arguments. The author takes full responsibility for all mathematical results and the contents of this manuscript.

\end{document}